\documentclass[11pt]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Periodic returns for the Ricci quotient on a cotangent bundle},
  pdfauthor={Davide Colleluori}
}
\newenvironment{proof}{\par\noindent\textit{Proof.}\enspace}{\hfill\(\diamond\)\par}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\R}{\mathbf R}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex}{1.5ex}{\normalfont\bfseries\Large}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Periodic returns for the Ricci quotient on a cotangent bundle\par}
\medskip
\href{https://orcid.org/0009-0009-5145-5279}{Davide Colleluori}\par
\smallskip

\end{center}
\begin{abstract}
For the Ricci quotient Hamiltonian of a connected smooth Riemannian manifold without boundary, every trajectory is periodic or stationary precisely when the metric is Einstein. The obstruction comes from the change of the Liouville one-form under a degree-zero Hamiltonian flow. Along any arc transverse to the energy levels, the positive return times form a discrete set of parameter--time pairs. The round product metric on $S^2\times S^1$ confines every trajectory, although the underlying manifold admits no Einstein metric.
\end{abstract}

\section{Returns along an energy-transverse arc}
Let $M$ be a connected smooth Riemannian manifold of positive dimension without boundary, and let $P=T^*M\setminus 0_M$. The metric identifies $TM\setminus 0_M$ with $P$. Taghavi asks whether a manifold admitting no Einstein metric can have a metric for which every trajectory of
\begin{equation}\label{eq:ricci}
 H(q,p)=\frac{\Ric_q(v,v)}{g_q(v,v)},\qquad v=p^\sharp,
\end{equation}
is periodic or stationary, or for which every trajectory stays in a compact set \cite{mo}. The Hamiltonian also appears in \cite[\S4, Eq.~(7)]{paper}. We use the Ricci convention for which the unit sphere has positive Ricci curvature. The opposite convention in \cite[\S2, Eqs.~(3)--(4)]{paper} sends \(H\) to \(-H\) and reverses time. Time reversal preserves both trajectory properties.

Write $\pi:T^*M\to M$ and $\theta_{(q,p)}(w)=p(d\pi(w))$. We use $\omega=-d\theta$ and $\iota_X\omega=dH$. For any smooth $H$ satisfying $H(q,rp)=H(q,p)$ for $r>0$, Hamilton's equations and differentiation in $r$ give
\[
 \theta(X)=\sum_i p_i\frac{\partial H}{\partial p_i}=0.
\]
Hence $\mathcal L_X\theta=-dH$ by Cartan's formula. Along the maximal local flow $\Phi$, the energy is conserved. Integrating the pullback derivative at fixed initial point gives
\begin{equation}\label{eq:pullback}
 (\Phi_t)^*\theta=\theta-t\,dH
\end{equation}
on the open domain of $\Phi_t$. For the flow and differential-form identities used here, see \cite{smooth}.

Colin de Verdi\`ere and Saint-Raymond use the same Euler identity for two-dimensional waves. They project the Hamiltonian trajectories on a conic energy surface to its quotient by positive rescaling of covectors, where a closed leaf returns to the same base point and covector ray \cite[\S3]{waves}. A return in Lemma~\ref{lem:arc} also requires the covector to regain its original magnitude.

\begin{lemma}\label{lem:arc}
Let $\gamma:I\to P$ be a smooth arc on an open real interval such that $(H\circ\gamma)'$ is nowhere zero. The pairs $(s,t)$ with $s\in I$, $t>0$ and $\Phi_t(\gamma(s))=\gamma(s)$ form a discrete, at most countable subset of $I\times(0,\infty)$. In particular at most countably many parameters have a positive return.
\end{lemma}
\begin{proof}
Work in the open domain where the displayed flow is defined. At a return $(s,t)$, write $x=\gamma(s)$ and take a chart $u$ about $x$. Both endpoints of the flow lie in that chart for all nearby pairs $(a,b)$. The coordinate difference
\[
 F(a,b)=u(\Phi_b(\gamma(a)))-u(\gamma(a))
\]
vanishes precisely at nearby returns. In the tangent coordinates given by $du_x$, its derivative has columns
\[
 w=(d\Phi_t)_x\gamma'(s)-\gamma'(s),\qquad X_x.
\]
By \eqref{eq:pullback}, $\theta_x(w)=-t(H\circ\gamma)'(s)\ne0$, whereas $\theta_x(X_x)=0$. Also $X_x\ne0$ because $dH_x\ne0$ and $\omega$ is nondegenerate. The two columns are independent. Two coordinate components of $F$ therefore have an invertible Jacobian. The inverse function theorem isolates the zero $(s,t)$. Finally, a discrete subset of the plane is countable: in a countable base, assign to each point a basic neighborhood meeting the subset in that point alone. Projection to $I$ preserves countability.
\end{proof}

\begin{theorem}\label{thm:degree0}
If every trajectory of a smooth degree-zero Hamiltonian on $P$ is periodic or stationary, then $dH=0$ throughout $P$.
\end{theorem}
\begin{proof}
If $dH_x\ne0$, the submersion theorem gives an arc through $x$ with $H(\gamma(s))=s$ on a nonempty open interval about $H(x)$. Its points are all regular. Lemma~\ref{lem:arc} implies that some point on the arc has no positive return, contradicting periodicity. This argument uses the local flow domain and requires no completeness assumption on $g$.
\end{proof}

\section{The Ricci quotient}
\begin{corollary}
For \eqref{eq:ricci}, every trajectory is periodic or stationary if and only if $g$ is Einstein. In that case every trajectory is stationary.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:degree0}, $H$ is locally constant. In dimension at least two each punctured cotangent fiber is connected, so $H$ has a single value $c(q)$ on each fiber. Evaluating on any local nowhere-zero covector field shows that $c$ is locally constant, and connectedness of $M$ makes it constant. Polarizing $\Ric_q(v,v)=c\,g_q(v,v)$ now gives $\Ric=cg$. In dimension one $\Ric=0$. Conversely, $\Ric=cg$ with $c$ constant makes $H=c$ and $X=0$.
\end{proof}

The criterion applies separately on each connected component. If disconnected manifolds are allowed and the Einstein equation is required to have one constant across all components, the disjoint union of the round \(S^2\) and a closed hyperbolic surface of genus two gives a periodic-or-stationary example. Each flow is stationary. The Gauss--Bonnet theorem forces positive and negative Einstein constants on the respective components for any Einstein metrics there, so they cannot share a single constant.

The critical points asked about in \cite{mo} also have an intrinsic description. Write $A_q$ for the self-adjoint endomorphism defined by $g_q(A_qv,w)=\Ric_q(v,w)$. Then $(q,p)$ is critical precisely when
\[
 A_qv=H(q,p)v,\qquad (\nabla_w\Ric)_q(v,v)=0\quad(\forall w\in T_qM).
\]
Indeed, varying $v$ at fixed $q$ in direction $u$ gives $2g_q(A_qv-Hv,u)/|v|^2$. Varying $q$ in direction $w$ and transporting $v$ parallel gives $(\nabla_w\Ric)_q(v,v)/|v|^2$. These variations span the tangent space.

\section{Compact confinement}
Equip $S^2\times S^1$ with its product metric, using the unit round sphere. Under the product cotangent decomposition, put $A=|p_{S^2}|^2$ and $B=|p_{S^1}|^2$. The Ricci tensors on the factors are respectively $g_{S^2}$ and zero, so $H=A/(A+B)$. The functions $A$ and $B$ depend on disjoint canonical coordinate pairs and their Poisson bracket vanishes. Thus $A+B$ is conserved. Every nonzero initial covector lies on a level $A+B=c>0$, a sphere bundle of fixed radius over a compact base. That level is compact in $P$. Consequently the trajectory exists for all time and remains in that compact set.

The manifold admits no Einstein metric. Any such metric would be complete by compactness, and in dimension three an Einstein metric has constant sectional curvature. In positive curvature the Bonnet--Myers theorem would make its fundamental group finite, whereas $\pi_1(S^2\times S^1)=\mathbf Z$. In nonpositive curvature the Cartan--Hadamard theorem would make its universal cover contractible, whereas $S^2\times\R$ retracts onto $S^2$ \cite{riemannian}.

\paragraph{Scope and formalization.}
The two trajectory answers are checked in Lean~4 on \(TM\setminus 0_M\), with the symplectic form pulled back from the cotangent bundle by the metric isomorphism. In the namespace \texttt{Taghavi.Solution}, the theorem \texttt{periodic\_iff\_einstein} states the periodic-or-stationary criterion and \texttt{no\_periodic\_example} gives its consequence for manifolds admitting no Einstein metric. The theorem \texttt{compact\_confinement} gives the example on \(S^2\times S^1\). It quantifies over all smooth metrics in the Einstein obstruction and gives global solutions and compact confinement for the round product metric. The proof connects Mathlib's Levi-Civita connection to the one in DifferentialGeometry \cite{dg}, which supplies the three constant-curvature covering results. The critical-point calculation above is given in the manuscript. The further questions in \cite{mo} about equivalence with the geodesic flow, ergodicity, and Poisson commutation remain outside the scope of this article.

\paragraph{Contributions and use of AI.}
Davide Colleluori led the project and the preparation of the manuscript. Under human direction, OpenAI models and Claude (Anthropic) contributed to the mathematical arguments and Lean development. OpenAI models drafted the manuscript and integrated the final proofs. The proof checker audits the final declarations and their axiom dependencies.

\noindent Manuscript licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Lean source code is licensed under Apache 2.0.

\end{document}